\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\1}{\mathbf 1}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\dd}{\mathrm d}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\hypersetup{pdftitle={The exact uniform mixing rate for Gaussian and Brownian limits},pdfauthor={Obinna Okechukwu},
 pdfsubject={Probability theory. The exact uniform mixing rate for Gaussian and Brownian limits},pdfkeywords={uniform mixing, central limit theorem, invariance principle, truncated variance}}
\title{The exact uniform mixing rate\\for Gaussian and Brownian limits}
\author{Obinna Okechukwu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How fast must uniform mixing decay to force the central limit theorem? A sufficient condition from Ibragimov's maximal correlation theorem is $\sum_j\sqrt{\phi(2^j)}<\infty$. Adamczewski has proposed a counterexample to the conjecture that uniform mixing alone suffices. We determine the exact condition on a nonincreasing upper bound $h(k)\to0$. The condition $\sum_{j\ge1}h(2^j)/\sqrt j<\infty$ is necessary and sufficient for convergence of the variance-normalized partial-sum process to standard Brownian motion for every centered strictly stationary square-integrable sequence with diverging partial-sum variance and $\phi\le h$. The same criterion holds at Peligrad's absolute-moment normalization for infinite, slowly varying truncated variance and $\phi(1)<1$. When the series diverges, we can prescribe any $\delta>0$. In each class we then construct an example with $\phi\le\delta h$ for which no affine normalization gives a nondegenerate limit. The factor $\sqrt j$ arises from comparing many block lengths across one cut. In the converse construction, Gaussian perturbations allow the squared costs of many small corrections to add.
\end{abstract}


\section{Introduction}
How fast must the influence of the past on the future decrease to force a Gaussian limit for partial sums? We ask for a condition on an upper bound for that influence, valid for all stationary sequences with the stated marginal and variance properties.

Let $X$ be a centered, strictly stationary integrable sequence. Write $S_n=\sum_{i=1}^nX_i$, $S_0=0$, $b_n=\E|S_n|$, and $\sigma_n^2=\Var S_n$ when finite. Let $\phi(k)$ be the supremum of $|\PP(B\mid A)-\PP(B)|$ over events $A$ of positive probability through time zero and $B$ from time $k$ onward. For nonincreasing $h(k)\downarrow0$ put
\[
 A(x)=\sum_{1\le j\le\log_2 x}\frac{h(2^j)}{\sqrt j},\qquad
 \mathcal I(h)=A(\infty).
\]
All process limits use $t\in[0,1]$ with the Skorokhod $J_1$ topology. Write $B$ for standard Brownian motion.

The two normalizations in the following result agree asymptotically in the finite-variance case when the central limit theorem holds. The first absolute moment remains available when the variance is infinite.

\begin{theorem}[Uniform mixing and Brownian limits]\label{main}
If $\mathcal I(h)<\infty$, every sequence with $\phi(k)\le h(k)$ has the following properties under the indicated marginal assumptions.
\begin{enumerate}
\item If $\E X_0^2<\infty$ and $\sigma_n\to\infty$, then $\liminf_n\sigma_n^2/n>0$ and $S_{\fl{nt}}/\sigma_n\Rightarrow B(t)$. The same conclusion about the process holds at divisor $\sqrt{\pi/2}\,b_n$.
\item If $\phi(1)<1$ and $H(x)=\E[X_0^2\1_{\{|X_0|\le x\}}]$ is slowly varying and tends to infinity, then $S_{\fl{nt}}/(\sqrt{\pi/2}\,b_n)\Rightarrow B(t)$. Slow variation means $H(ax)/H(x)\to1$ for every $a>0$.
\end{enumerate}
If $\mathcal I(h)=\infty$, then in \emph{each} class, for every $\delta>0$, there is an example with $\phi(k)\le\delta h(k)$ at all lags, $b_n\to\infty$, and no deterministic affine normalization giving a nondegenerate full-sequence limit. Both examples have dominated variation, meaning $\liminf_{x\to\infty}\PP(|X_0|>2x)/\PP(|X_0|>x)>0$.
\end{theorem}

For instance, if $h(k)\asymp (\log k)^{-p}$ eventually, the dividing exponent is $1/2$, with convergence guaranteed for $p>1/2$. At $p=1/2$ the further factor $(\log\log k)^{-q}$ gives a guarantee exactly for $q>1$. These distinctions follow by substitution in $\mathcal I$. The counterexamples below fail already for the marginal at $t=1$ of the normalized paths.

\subsection{The two conjectures and the rate question}
Ibragimov's question \cite[p.~393, Problem~(3)]{il} and the functional version due to Iosifescu \cite[p.~56]{io} ask whether uniform mixing suffices under the finite-variance assumptions above. See also Peligrad \cite[Conjectures 1.1--1.2]{pe90}. Bradley \cite[p.~114]{br} gives the history and the exact references. Borovkov et al.\ \cite[p.~574]{bor} describe the scalar problem as open in 2023. Adamczewski's September 2026 repository \cite{ad} presents a candidate counterexample with a subsequence converging to zero at the standard deviation scale. The present question concerns a prescribed bound at \emph{every} lag. Moreover, collapse at one scale leaves open the possibility of convergence after a change of scale. Our two limiting laws exclude that possibility. We use the ideas of bounded corrections, fresh smoothing noise and rare observations in \cite[\S\S2--7]{ad}. The proof here is independent of the validity of that announcement.

Two earlier phenomena help distinguish the questions. Herrndorf \cite{ha} obtained tight sums with linear variance for strong mixing in the sense of $\alpha$ (see also \cite[p.~808]{bp}). Uniform mixing rules this out by Peligrad's theorem. Bryc and Kaftal \cite[Theorem~4]{bk} constructed a noncommutative Gaussian example with divergent sublinear variance. Their question about a classical analogue concerns exactly the variance regime in which the linear lower bound can fail.

Peligrad \cite[Conjecture 1.3]{pe90} asked for the Brownian conclusion at $\sqrt{\pi/2}\,\E|S_n|$ under slow variation and $\phi(1)<1$. Her Theorem~2.1 treats tails regularly varying with exponent $-2$. Our infinite-variance construction gives a negative answer under the proposed slow variation hypothesis. Its tail has large changes in slope between successive ranges of observations. Dominated variation controls the ratio at a doubling and allows these changes.

For earlier results on stationary rows and on infinite variance under maximal correlation assumptions see Samur \cite{sam} and Bradley \cite{br88}, compared by Peligrad \cite[pp.~294--295]{pe90}. Matsui and Mikosch \cite{mm} work with sequential regular variation of index two and asymptotic independence of block sums. The hypothesis here is on a single truncated second moment. The distinction also arises in the marginal criteria of Grin' \cite{grin,gr20}. In the terminology of \cite[pp.~6--7]{gr20}, choosing $\delta$ small gives distributions in $\mathcal N\setminus\mathcal N_1$, since even attraction with an unspecified affine normalization fails. The sufficient condition attributed there to Klokov bounds the limiting ratios of $x^2\PP(|X_0|\ge x)$ above and away from zero by constants uniform in the dilation factor. A lower bound at factor two need not be uniform over its powers.

There is a further distinction between full convergence and partial attraction. Berkes and Philipp \cite[Theorem~1]{bp} obtain a normal limit along a subsequence with centering and scaling of their choice when $\phi(1)<1/4$ and a marginal tail ratio has lower limit zero. In both of our examples we can arrange this strict lag-one inequality. The ratio $x^2\PP(|X_0|>x)/H(x)$ tends to zero by finite variance or by slow variation, respectively. Thus a Gaussian subsequence coexists with the two incompatible limits used below.

For comparison let $\rho(k)$ be the maximal absolute correlation of square-integrable past and future variables across the same gap. Ibragimov's theorem \cite{ib} gives the scalar central limit theorem for $\sum_j\rho(2^j)<\infty$. The inequality $\rho(k)\le 2\sqrt{\phi(k)}$ (proved below, see also \cite{br}) gives the sufficient rate condition $\sum_j\sqrt{\phi(2^j)}<\infty$, which for the log powers requires $p>2$. Peligrad \cite{pe85} obtains the functional limit from a positive lower bound on the variance per observation. We derive that lower bound directly from $\mathcal I(h)<\infty$. This also locates the role of the rate in relation to Herrndorf \cite[Theorems~2.1--2.2 and Remark~4.3]{herr}. The obstruction described in his remark starts with a process whose variance per observation has lower limit zero. Our estimate precludes that starting point, while the examples force scalar failure without a further modification of the paths.

\subsection{Why the square root occurs}
Consider the cost of replacing the second half of a sum by an independent copy at each of $J$ successive doublings. Estimating each replacement separately spends the mixing bound $J$ times. Place every midpoint at time zero instead. After freezing the past we have one future statistic, a sum of $J$ tests. A stopping argument lets us pay for its fluctuations, of order $\sqrt J$, even though uniform mixing controls bounded functions only. Overlapping tests are the obstacle. We split off successively shorter intervals and compare a short test with many of its translates before estimating its covariance with a long test. Grouping $J\le j<2J$ then gives the series in Theorem~\ref{main}.

Conversely, a correction at one window length changes the conditional mean of a Gaussian vector. With geometrically spaced windows, squared displacements add up to a constant factor. A fixed bound on their sum of squares allows a total correction proportional to $\sqrt J$ over $J$ lengths. This accounts for the same series on the construction side. We first treat finite variance, then identify the extra term needed in the infinite-variance case, and finally build both examples.

\section{From the rate series to linear variance growth}
\label{sec:sharp}

\begin{proposition}[Linear lower bound]\label{linear}
Suppose that $X$ is strictly stationary, centered and square integrable, $\sigma_n\to\infty$ and
\[
 \sum_{j\ge1}\frac{\phi(2^j)}{\sqrt j}<\infty .
 \tag{S}
\]
Then $\liminf_n\sigma_n^2/n>0$.
\end{proposition}

\subsection{A comparison lemma for separated observations}

If a sum of tests is stopped, the part after stopping may be large. We stop high enough that even its best prediction cannot erase the crossing.

\begin{lemma}[Stopping a sum of tests]\label{stop}
Suppose $Y_1,\ldots,Y_b$ are observations on successive intervals separated by at least $k$ steps and at least $k$ steps from the past $A$ through time zero. Write $r$ for an upper bound on the mixing coefficient at $k$. Take deterministic centered tests $g_i(Y_i)$, with $|g_i|\le B$ and $\sum_i\E g_i^2=V^2$. Let $W$ be an upper bound for the $L^2$ norm of every suffix sum. For $r\le1/24$,
\[
 \left\|\E\Big[\sum_i g_i(Y_i)\,\Big|\,A\Big]\right\|_\infty
       \le r(19W+3B).
 \tag{S1}
\]
\end{lemma}

\begin{proof}
The observations are real vectors or sequences. For almost every history the conditional future law is within $r$ of its marginal in total variation. Indeed the event definition gives the bound simultaneously on a countable generating algebra, and then approximation for both measures gives it for all events.

Let $\mathcal F_i$ be the full history through the end of interval $i$, with $\mathcal F_0$ the history $A$. Write
\[
 H_i=\sum_{l>i} g_l(Y_l),\qquad
 D=\max_{0\le i\le b}\|\E(H_i\mid\mathcal F_i)\|_\infty .
\]
If $W=0$ the claim is immediate. Otherwise, for each suffix stop its running sum the first time its absolute value exceeds $L=D+8W$, or at the end if this never happens. The probability of a crossing is at most $1/64$. Indeed on each first crossing at $l$ we have $|\E(H_i\mid\mathcal F_l)|\ge L-D$, so conditional Jensen and disjointness give the bound. In detail, with $C_l$ the first-crossing event,
\[
 64W^2\sum_l\PP(C_l)\le\sum_l \E[\1_{C_l}\E(H_i^2\mid\mathcal F_l)]\le W^2.
\]
Given $\mathcal F_i$ the crossing probability is at most $1/64+r$, because it is a future event.

The stopped sum is bounded by $L+B$, so its conditional and unconditional means differ by at most $2r(L+B)$. Its omitted remainder on a crossing at $l$ is $H_l$, of conditional mean bounded by $D$ in absolute value. The forecast is counted once under each law, with crossing probabilities at most $1/64+r$ and $1/64$. Consequently
\[
 D\le 2r(D+8W+B)+(2/64+r)D .
\]
The remaining coefficient of $D$ is at least $1-1/32-3/24=27/32$. Thus $D\le r(19W+3B)$, proving (S1). There is no restriction on the number of tests. The stopping level includes $D$ itself so that future cancellation cannot hide a crossing.
\end{proof}

A convenient corollary is $D\le744r(V+B)$ when $r\sqrt b\le1$. Indeed a valid choice is $W^2=V^2+2D\sqrt b\,V$ by expanding each suffix square and conditioning $g_l H_l$ on $\mathcal F_l$. Substitution gives $W^2\le V^2+2(19W+3B)V$, so $W\le39(V+B)$.

We will freeze $A=a$ before choosing the tests. The bound applies simultaneously when their dependence on a finite real parameter is continuous, by first using a countable dense parameter set and then bounded convergence. We can thus compare the conditional and marginal expectations of a sum of such tests with fixed signs, centering each test under its marginal at the frozen parameter. For an original process paired with an independent copy, $r=2\phi(k)$ suffices. The conditional laws factor, and total variation between products is at most the sum of the two distances.

\subsection{A bounded substitute for variance}

We need a truncated quadratic that tolerates averaging two independent copies. A hard cutoff creates a first-order error at its corner. We subtract one higher power so that the derivative vanishes at the join.

Fix $0<\eta<1/4$ and an integer $m\ge2$ with $(2m-2)\eta>1$. For $R\ge1$ set $u_R(x)=\min(|x|,R)$ and
\[
 f_R(x)=u_R(x)^2-\frac{u_R(x)^{2m}}{mR^{2m-2}} .
\]

\begin{lemma}[Averaging]\label{average}
This function increases with $R$, is $2R$-Lipschitz and lies between $u_R^2/2$ and $u_R^2$. For independent symmetric identically distributed $A,B$ and $\E u_R(A)^2\le C$,
\[
 \E f_R((A+B)/\sqrt2)\ge \E f_R(A)+c_m R^{2-2m}\E u_R(A)^{2m}-C_{m,C}R^{2-2m} .
 \tag{P1}
\]
\end{lemma}

\begin{proof}
To prove this let $u=u_R(x),v=u_R(y)$ and put
\[
 D=f_R((x+y)/\sqrt2)+f_R((x-y)/\sqrt2)-f_R(x)-f_R(y).
\]
There exist constants $c_m>0$, $B_m<\infty$ such that
\[
 R^{2m-2}D\ge c_m(u^{2m}+v^{2m})
    -B_m(u^{2m-2}v^2+v^{2m-2}u^2).
\]
For $|x|,|y|\le R$ the defining polynomial is a global lower bound on $f_R$, since it decreases beyond $R$ in absolute argument. Expand the first two terms with that polynomial. The quadratic terms cancel, the pure powers have coefficient $(1-2^{1-m})/m>0$, and each mixed even power is bounded by the indicated mixed sum. If $|x|\ge R$ and $|y|\le aR$, then
$D/R^2\ge 2f_1((1-a)/\sqrt2)-f_1(1)-a^2$ for $0\le a<1$. This is positive for sufficiently small fixed $a=a_m$ by its value at zero. If $|x|\ge R$ and $|y|>a_mR$, enlarge $B_m$ using $D\ge-2R^2$. Interchange $x,y$ if needed. Taking expectations, the mixed term factors. The bound
$B_m C z^{2m-2}\le(c_m/2) z^{2m}+C_{m,C}$ and symmetry now give (P1) with a smaller $c_m>0$. For a concrete choice take $m=6$. The pure coefficient before estimating the mixed terms is $31/192$. At $a=1/100$ the displayed lower bound exceeds $0.14$, so the pointwise coefficient can be $1/8$ and (P1) holds with $c_6=1/16$.
\end{proof}

\subsection{Passing smallness to shorter blocks}

Let $S'_n$ be made from an independent copy of the process. Write $Z_n=S_n-S'_n$ and
\[
 d_n(t)=1-|\E e^{itS_n}|^2=\E(1-\cos(tZ_n)).
\]

\begin{lemma}[Backward comparison]\label{back}
For fixed sufficiently large $K$ and some finite $C_0$, for $n\ge K$ we have
\[
 d_{2n}(t)\le1/4\quad\Longrightarrow\quad
 d_n(t)\le q d_{2n}(t)+C_0 t^2,\qquad q=2/3 .
 \tag{P2}
\]
\end{lemma}

\begin{proof}
Indeed, if $V$ is a complex future variable across a gap $K$, then
$\|\E(V\mid\text{past})-\E V\|_2\le 2\sqrt{\phi(K)}\|V-\E V\|_2$.
For a simple centered variable with values $v_i$ on partition cells of probabilities $p_i$, the conditional probabilities $p_i'$ satisfy $\sum|p_i'-p_i|\le 2\phi(K)$ by taking all cell unions. Thus the square of the conditional mean is at most $2\phi(K)\sum|v_i|^2(p_i'+p_i)$. Integrate and approximate to get the claim. Choose $2\sqrt{\phi(K)}\le 1/16$.

Take $U,V$ to be the two unit complex exponentials for consecutive sums of length $n$ at frequency $t$. Delete the first $K$ terms of the second block to obtain $V'$ with $\|V-V'\|_2\le K|t|\|X_0\|_2=b$. Since both original centered norms are $\sqrt{d_n(t)}$, the preceding estimate bounds $|\E UV-\E U\E V|$ by
\[
 \sqrt{d_n(t)}\big((\sqrt{d_n(t)}+b)/16+b\big)\le d_n(t)/8+C' b^2.
\]
Consequently $(7/8)d_n(t)\le1-|\E e^{itS_{2n}}|+C'b^2$. Divide the defect $d_{2n}$ by $1+\sqrt{1-d_{2n}}$ to obtain (P2).
\end{proof}

Put $H_n(T)=\E\min((Z_n/T)^2,1)$. We have
\[
 \sup_{|t|\le 1/T}d_n(t)\le2H_n(T),\qquad
 H_n(T)\le C_1\int_0^1 d_n(u/T)\,\dd u
\]
since $1-\sin x/x\ge c\min(x^2,1)$ for some $c>0$. If $H_N(T)\le1/16$ and $T$ is sufficiently large, (P2) iterates without leaving $d\le1/4$. For $N=2^\nu r$ with $r\ge K$ it gives
\[
 H_r(T)\le C_2\big(q^\nu H_N(T)+T^{-2}\big).
 \tag{P3}
\]
One can use $c=1/8$ by the sine expansion on $[0,1]$, monotonicity of $\sin x/x$ up to 2 and $1-1/x$ beyond 2. Thus the right side of (P3) can be taken to be $16 q^\nu H_N(T)+24 C_0/T^2$. The coefficient $q$ works because $8/(7(1+\sqrt{3/4}))<2/3$.

Also, for all sufficiently large $j$,
\[
 H_{2^j}(2^{j/4})>1/16.
 \tag{P4}
\]
Choose \emph{first} a fixed $l$ with $r=2^l\ge K$ and $\sigma_r^2>C_0/(1-q)$, possible by variance divergence. If (P4) fails along a sequence of $j$, iterate (P2) at $t=2^{-j/4}$ down to $r$. Then
\[
 \frac{d_r(t)}{t^2}\le q^{j-l}2^{j/2}+\frac{C_0}{1-q}.
\]
The left side tends to $\E Z_r^2/2=\sigma_r^2$, whereas $q\sqrt2<1$. This contradiction starts the iteration without assuming any growth rate for $\sigma_n$.

\subsection{Preventing loss of variance}

Fix a large dyadic starting index $j_0$ and let
\[
 T_j=2^{j/2-j_0/4},\quad R_j=j^\eta,\quad
 U_j=\E f_{R_j}(Z_{2^j}/T_j)\qquad(j\ge j_0).
\]
Thus $T_j\ge2^{j/4}$. By (P4), $U_{j_0}>1/32$. For as long as $U_j$ exceeds $1/32$ the desired lower bound already holds. We only have to control steps with $U_{j+1}\le1/32$. At such a step put $n=2^j$, $R=R_j$, $T=T_{j+1}$. Then
\[
 H_{2n}(T)\le1/16,\qquad R^2H_{2n}(RT)\le2U_{j+1}.
\]
Apply (P3) at $RT$ with $\nu=1$. This gives
$\E u_R(Z_n/T_j)^2\le 2R^2 H_n(RT)\le C$
uniformly. Therefore (P1) applies to two independent copies of $Z_n/T_j$.

Align adjacent length-$n$ blocks across time zero. In the future block delete its first $l_j=2^{j-\lceil12\log_2 j\rceil}$ observations. This is a dyadic length at least $K$ for all large $j$. By (P3) at $T$,
\[
 H_{l_j}(T)\le C_4(j^{-6}+T^{-2}),
\]
since $q<2^{-1/2}$. In both the actual pairing and the independent pairing, deleting these observations changes the expected $f_R$ of the combined sum divided by $T$ by at most
$2R^2\E\min(|Z_{l_j}|/T,1)\le C_5 R^2 j^{-3}$ by the Lipschitz and range bounds. Denote by $e_j$ the absolute difference between actual and independent expectations after deletion, defined for all steps. Dropping the positive correction in (P1), using $T=\sqrt2 T_j$ and $f_{R_{j+1}}\ge f_R$, we have proved
\[
 U_{j+1}\ge U_j-C_6\left(j^{-(2m-2)\eta}+j^{2\eta-3}\right)-e_j
 \qquad\text{whenever }U_{j+1}\le1/32 .
 \tag{P5}
\]

\subsection{Summing the errors without losing logarithms}

The error $e_j$ measures a difference of two expectations. Estimating it by the supremum of the test would cost a factor $R_j^2$ at each index. The following estimate simultaneously eliminates that factor and replaces the number of indices by its square root.

\begin{lemma}[A common cut]\label{joint}
For dyadic $J$ restrict attention to $J\le j<2J$ with $U_{j+1}\le1/32$. Then, for all large $J$,
\[
 \sum_j e_j\le C\sqrt J\,r,\qquad r=2\phi(\fl{2^{J/2}}).
 \tag{S2}
\]
\end{lemma}

By monotonicity, (S) implies summability of $\sqrt J\,r$ over dyadic $J$ (group the terms of (S) between $J/4$ and $J/2$). In particular $r\sqrt J\le1$ for all sufficiently large $J$. The estimate itself will hold without (S).
\begin{proof}
We split the future tests into differences supported on intervals that stay away from the cut. Figure~\ref{fig:cut} shows the first nontrivial overlap.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth]
\draw[->] (-3.1,0)--(9,0) node[right] {time};
\draw[densely dashed] (0,.04)--(0,2);
\node[below] at (0,0) {$0$};
\foreach \y/\z/\name in {1.58/8/j,1.04/4/{j-1},.50/2/{j-2}}{
\draw[very thick](-.35*\z,\y)--(0,\y);
\draw[line width=2pt](.25*\z,\y)--(\z,\y);
\draw[thick,fill=white] (.25*\z,\y) circle(.052);
\fill (\z,\y) circle(.052);
\node[right] at (\z,\y) {$2^{\name}$};
}
\node[above] at (-1.6,1.77) {frozen past};
\node[above] at (4.3,1.77) {future intervals for $\nu=2$};
\end{tikzpicture}
\caption{All comparisons use the same past. Successive future intervals overlap. Taking every third index leaves a gap between intervals in the same class. The blank segment to the right of zero remains available for mixing.}\label{fig:cut}
\end{figure}

At step $j$ write $x_j$ for the symmetrized sum on the past interval $[1-2^j,0]$ divided by $T=T_{j+1}$. Write $y_{j\nu}$ for the symmetrized sum over $(2^{j-\nu},2^j]$ divided by $T$, $0\le \nu\le \nu_j=\lceil12\log_2 j\rceil$. Thus $y_{j0}=0$, and $y_{j \nu_j}$ is precisely the future sum after deletion. By (P3) at $RT$ for $R=R_j$, with the terminal length $2^{j+1}$,
\[
 \E u_R(x_j)^2\le C,\qquad
 \E u_R(y_{j\nu}-y_{j,\nu-1})^2\le C(q^{\nu+1}+T^{-2})\le C' q^\nu
 \quad (1\le \nu\le \nu_j).
\]
Indeed the added interval has length $2^{j-\nu}$, and $T$ grows exponentially in $j$.

Only the interaction
\[
 I_R(x,y)= f_R(x+y)-f_R(x)-f_R(y)
\]
contributes to a difference between actual and independent expectations. Its increment satisfies
\[
 |I_R(x,y+z)-I_R(x,y)|\le C_m u_R(x)u_R(z).
\]
For $|x|,|z|\le R$ use the Lipschitz bound on $f_R'$ independent of $R$, obtained by differentiating the polynomial and using the zero slope at the joins. If just one argument is large use the $2R$-Lipschitz bound in the other. If both are large use the range bound.

Telescope $I_R(x_j,y_{j \nu_j})$ over $\nu$. For fixed $\nu\ge1$ use indices with $\nu_j\ge \nu$, in residue classes modulo $\nu+1$. Within each class the intervals $(2^{j-\nu},2^j]$ are separated from each other and from the past by at least $\fl{2^{J/2}}$ for large $J$. Freeze the past, and take as tests the increments
\[
 I_R(x_j,y_{j\nu})-I_R(x_j,y_{j,\nu-1})
\]
with deterministic signs chosen to sum absolute differences of actual and independent expectations. Center under the marginal future with $x_j$ fixed. Call the resulting test $g_j$, and put $a_j=u_{R_j}(x_j)$ for this paragraph. In a class of size $b$ the tests are bounded by $B=C_m(2J)^{2\eta}$ with
\[
 \|g_j\|_2\le C_m a_j q^{\nu/2},\qquad V^2\le C_m q^\nu\sum_j a_j^2 .
\]

The preceding corollary of (S1) would suffice when $r\sqrt J\le1$. We give a direct estimate for $W$ that is uniform even when this product is large.

\lead{Translate the short interval inside the scale of the long one} All norms for the next argument are under the marginal law with the parameters fixed. Write $g_j^{(d)}$ for the same test with all its future intervals shifted by $d$. For $i<j$ in a class there are constants $C$ and $\theta<1$ such that
\[
 |\E g_i g_j|\le C a_i a_j q^{\nu/2}\theta^{j-i}. \tag{T}
\]
Indeed set $s=\fl{(j-i)/2}$ and $d_v=v2^{i+1}$ for $0\le v<2^s$. Stationarity lets us average $\E g_i^{(d_v)}g_j^{(d_v)}$ without changing the answer. The short tests are now separated by at least $2^i$. At every bisection the two halves of their sum have correlation at most $1/2$ for large $J$, by the covariance bound in (P2) for the paired process. Thus
\[
 \left\|2^{-s}\sum_v g_i^{(d_v)}\right\|_2\le (3/4)^{s/2}\|g_i\|_2 .
\]
The long test barely moves. Each of its two interval sums changes by two endpoint sums of length $d_v$. Write $d_v$ in binary, using at most one length $2^u$ for each $i+1\le u\le i+s$. By (P3) at $R_j T_{j+1}$,
\[
 \left\|u_{R_j}(Z_{2^u}/T_{j+1})\right\|_2
 \le C\big(q^{(j+1-u)/2}+T_{j+1}^{-1}\big).
\]
The cap $u_R$ is subadditive, and the centering constant is unchanged. For each of the two long intervals the identity for its shift is a difference of endpoint sums even if the original and shifted intervals are disjoint. The sum of the geometric parts of the last display is bounded by $C q^{(j+1-i-s)/2}\le C q^{(j-i)/4}$. The interaction bound therefore gives
\[
 \|g_j^{(d_v)}-g_j\|_2\le C a_j(q^{(j-i)/4}+s/T_{j+1}).
\]
This decays geometrically in $j-i$ after removing $C a_j$, even for $T_{j+1}\ge 2^{j/8}/\sqrt2$. Replace the long test by $g_j$ inside the average and apply Cauchy--Schwarz to the average and to the errors separately. This proves (T).

Summing (T) using $2a_i a_j\le a_i^2+a_j^2$ gives $W^2\le C q^{\nu/2}\sum_j a_j^2$ for every suffix. Averaging now over the past gives $\E W\le C\sqrt b\,q^{\nu/4}$. This is why only capped second moments of partial sums are needed. The bound (S1) and Cauchy--Schwarz over the classes now give
\[
 \sum_j e_j\le C_m r
 \sum_{\nu=1}^{\lceil12\log_2(2J)\rceil}
 \left(\sqrt{J(\nu+1)}\,q^{\nu/4}+(\nu+1)(2J)^{2\eta}\right)
 \le C'_m r\sqrt J .
\]
The first series after factoring out $\sqrt J$ converges, and $2\eta<1/2$. This proves (S2), uniformly in the starting index $j_0$. We may set $e_j=0$ at all other steps, since (P5) is needed only on the indicated set.
\end{proof}

\begin{proof}[Conclusion of the proof of Proposition~\ref{linear}]
The remaining errors in (P5) are summable since $(2m-2)\eta>1$ and $2\eta<1/2$. Choose $j_0$ so large that the combined total of all errors from $j_0$ onward is less than $1/64$. Formula (P5) now gives $U_j\ge1/64$ throughout by induction, since each step either stays above $1/32$ or loses at most the indicated error. Thus
\[
 \frac{2\sigma_{2^j}^2}{T_j^2}\ge U_j\ge1/64 ,
\]
giving a strictly positive linear variance lower bound on dyadic lengths. For $2^j\le n<2^{j+1}$ use a first block of length $2^j$, omit at most $K$ terms, and append the remaining block. The covariance estimate used in (P2) and the triangle inequality give $\sigma_n\ge \sqrt{1-1/16}\,\sigma_{2^j}-K\|X_0\|_2$. This proves the variance lower bound.
\end{proof}

\subsection{A direct proof in the linear lower bound regime}

Here we derive the implication from $\liminf_n\sigma_n^2/n>0$ to the standard Brownian limit under the standing finite-variance $\phi$-mixing assumptions. This implication is due to Peligrad \cite{pe85}. See also \cite[Corollary~2.2]{pe85} and the discussion in \cite[p.~114]{br}. We give the argument because the same bounds will be needed for a triangular array. The uniform integrability criterion for the scalar conclusion is Denker's \cite{den}.

\begin{proof}
Put $M_n=\max_{i\le n}|S_i|$, $Q_n=\max_{i\le n}|X_i|$. Fix an integer $K_*\ge1$ with $\phi(K_*)<1/128$. For all sufficiently large $n$ let
\[
 p_n(x)=\PP(M_n>x\sigma_n),\qquad z_n(x)=\PP(K_*Q_n>x\sigma_n).
\]
The variables $(K_*Q_n/\sigma_n)^2$ are uniformly integrable because
\[
 \E[(K_*Q_n/\sigma_n)^2\1_{\{K_*Q_n>x\sigma_n\}}]
 \le\frac{nK_*^2}{\sigma_n^2}\E[X_0^2\1_{\{K_*|X_0|>x\sigma_n\}}].
\]
All bounds below are uniform over sufficiently large $n$, and finitely many initial indices with positive variance cause no issue.

First $p_n(x)$ tends to zero uniformly as $x\to\infty$. Stop at the first crossing of $2x\sigma_n$ in absolute value, omit the next $K_*-1$ terms or as many as remain, and consider the remainder. By the variance comparison $\max_{l\le n}\sigma_l\le C\sigma_n$ (split after $l$, omit up to $K$ terms and apply the covariance bound as for the extension from dyadic lengths), Chebyshev and $\phi(K_*)$ bound the conditional probability that this remainder exceeds $x\sigma_n/2$ in absolute value by $\phi(K_*)+4C^2/x^2$, for each possible crossing time. A gap larger than $x\sigma_n/2$ requires $K_*Q_n>x\sigma_n/2$. Hence
\[
 p_n(2x)\le z_n(x/2)+x^{-2}+p_n(2x)(\phi(K_*)+4C^2/x^2).
\]

Next stop at the first crossing of $x\sigma_n$. If $K_*Q_n\le x\sigma_n$, the partial sums up to the end of the gap have magnitude at most $2x\sigma_n$, including the crossing term. To reach $4x\sigma_n$ a new partial sum after the gap must exceed $x\sigma_n$ in absolute value. Summing over first-crossing times gives
\[
 p_n(4x)\le z_n(x)+p_n(x)\big(\phi(K_*)+p_n(x)\big).
\]
In both arguments the large-gap event is charged unconditionally. Only the first-crossing time is conditioned on.

Write $F_n(x)=\E[(M_n/\sigma_n)^2\1_{\{M_n>x\sigma_n\}}]$, and define $G_n$ similarly for $K_*Q_n$. Choose $x_0$ so $\phi(K_*)+p_n(x)\le1/32$ for $x\ge x_0$. Using $F_n(x)=x^2p_n(x)+\int_x^\infty 2t p_n(t)\,\dd t$ yields
\[
 F_n(4x)\le 16 G_n(x)+\tfrac12 F_n(x)\qquad (x\ge x_0).
\]
Since $F_n(x_0)\le16x_0^2+F_n(4x_0)$, absorption first bounds $\sup_n F_n(x_0)$. Taking the upper limit now gives $\lim_{x\to\infty}\sup_n F_n(x)=0$ by the same inequality. Thus $(S_n/\sigma_n)^2$ is uniformly integrable.

For fixed $m$ take the $m$ consecutive increments between times $\fl{jn/m}$, $0\le j\le m$. Set $l=\fl{n/m}$. One rounding term per block has $L^2$ cost at most $\|X_0\|_2$. Remove $r_n\to\infty$ terms at each start with $r_n=o(\min(l,\sigma_l))$. Each retained sum has standard deviation $\sigma_l+o(\sigma_l)$. Their covariances are $o(\sigma_l^2)$ by the estimate in (P2), and the deleted terms have norm $o(\sigma_l)$ in total. Therefore $\sigma_n/\sigma_l\to\sqrt m$. The retained joint law is within $(m-1)\phi(r_n)$ in total variation of the product law by successive conditioning. In particular the characteristic function of $S_n/\sigma_n$ at $t$ differs from $(\E e^{it S_l/(\sqrt m\sigma_l)})^m$ by $o_n(1)$.

Uniform integrability of the squared standardized sums gives
\[
 \E e^{itS_l/(\sqrt m\sigma_l)}=1-t^2/(2m)+o_m(1/m)
\]
uniformly over sufficiently large $l$. Indeed the quadratic Taylor remainder divided by the squared argument is bounded and tends to zero at zero, so one can truncate the standardized sums at any fixed large magnitude. Sending $n$ and then $m$ to infinity gives the characteristic function $e^{-t^2/2}$, proving the CLT. The same block comparison gives independent Gaussian limits of variance $1/m$ on each fixed grid. The probability of at least one grid interval having an absolute partial sum above $\eta\sigma_n$ is at most $m\PP(M_{\lceil n/m\rceil}>\eta\sigma_n)$. This tends to zero as $n$ then $m$ tend to infinity by uniform integrability of the standardized squared maxima and the variance ratio. Outside that event linear grid interpolation costs at most $2\eta$ in the uniform distance. Convergence follows by grid interpolation of the continuous Brownian paths. Uniform integrability also gives $b_n/\sigma_n\to\sqrt{2/\pi}$.
\end{proof}

\section{Slowly varying truncated variance}
We prove the second positive assertion of Theorem~\ref{main}. The role of $\phi(1)<1$ is to ensure that a large jump retains a positive probability of being visible at the end of its block. Peligrad's stationary-row theorem \cite[Theorem~4.1]{pe90} also uses a variance lower bound after truncation. Our first task is to derive such a bound from the common envelope when the second moments escape every fixed interval.

\lead{Where does the variance enter?} For finite variance the proof starts the dyadic iteration at a fixed scale using (P4). After truncating a marginal of infinite variance almost all of its normalized second moment may sit on events too rare to be seen at that scale. There is a useful term in (P1) that was unnecessary for (P5). It pays for exactly those observations when the moving cutoff reaches their size.

\subsection{A lower bound for stationary rows}

\begin{lemma}[Escaping second moments]\label{rows}
Consider a triangular array whose $N$th row is a centered, strictly stationary process $Y_i$ of variance one. Suppress $N$ in the row notation. Suppose all rows have a common nonincreasing mixing bound satisfying (S), bounded by $p<1$ at lag one. Assume
\[
 \E[Y_0^2\1_{\{|Y_0|\le L\}}]\to0\quad(L<\infty),\qquad
 \E[Y_0^2\1_{\{|Y_0|>\epsilon\sqrt N\}}]\to0\quad(\epsilon>0).
 \tag{A}
\]
Then
\[
 \liminf_N N^{-1}\Var\Big(\sum_{i=1}^N Y_i\Big)>0 .
 \tag{B}
\]
\end{lemma}

\begin{proof}
Write $Z_n=\sum_{i=1}^n(Y_i-Y_i')$ for the difference of two independent copies. Use $T_j=2^{j/2}$, $R_j=j^\eta$, $w_j=R_j T_j$ and $U_j=\E f_{R_j}(Z_{2^j}/T_j)$. Every estimate from (P2), (P3), (P5) and (S2) is uniform in the row. They use the common mixing bound, the unit marginal variance and $T_j\ge 2^{j/4}$, and do not need (P4).

The positive correction in (P1) is at least
$c_m R^{2-2m}\E u_R(A)^{2m}\ge c_m R^2\PP(|A|>R)$.
Consequently at every step with $U_{j+1}\le1/32$,
\[
 U_{j+1}\ge U_j+c_m R_j^2\PP(|Z_{2^j}|>w_j)-\epsilon_j,
 \qquad \sup_{\rm rows}\sum_{j\ge j_0}\epsilon_j\to0 .
 \tag{D}
\]
Here we have combined the errors in (P5) and set them to zero at the other steps. In particular the supremum is outside the sum. The indices on which $U_{j+1}\le1/32$ depend on the row. Lemma~\ref{joint} bounds their whole contribution on $[J,2J)$ by the same summable majorant for every row. The other errors are bounded term by term.

\lead{A large observation leaves a trace at the endpoint} On the steps in (D), with $n=2^j$ and $w=w_j$, we claim
\[
 \PP(|Z_n|>w)\ge c n\PP(|Y_0|>8w)
 \tag{E}
\]
for all sufficiently large $j$, with $c>0$ independent of the row. Indeed (P3) at $R_jT_{j+1}$ gives $\E\min\{Z_n^2/w^2,1\}=O(R_j^{-2})$. In particular $\PP(|Z_n|>w/2)=o(1)$.

The paired process has mixing coefficient at lag one at most $1-\gamma$ with $\gamma=(1-p)^2>0$. The common mass of the conditional and marginal product laws is at least the product of their common masses, by taking the product of the two common submeasures. At large lags the usual doubled bound suffices.

First $\max_{l\le n}\PP(|Z_l|>w)=o(1)$. To see this, leave a fixed gap of $K$ terms after $l$ (or all remaining terms if fewer), with paired mixing coefficient below $1/4$ at lag $K$. Conditional on $Z_l>w$ or on $Z_l<-w$, the final remainder has the same weak sign with probability at least $1/4$, by symmetry. The gap exceeds $w/2$ in magnitude with probability $O(K^2/w^2)$. Thus
\[
 \tfrac14\PP(|Z_l|>w)\le \PP(|Z_n|>w/2)+O(K^2/w^2).
\]
Next stop when $|Z_l|$ first exceeds $2w$. At each crossing time the remaining sum has magnitude at most $w$ with conditional probability at least $\gamma-o(1)$. Hence
\[
 \PP\Big(\max_{i\le n}|Y_i-Y'_i|>4w\Big)
 \le \PP\Big(\max_{l\le n}|Z_l|>2w\Big)
 \le (2/\gamma)\PP(|Z_n|>w)=o(1).
\]
Finally split the event on the left according to its last exceedance. Given an exceedance at $i$, the probability of no later exceedance is at least $\gamma-o(1)$ by lag-one mixing. Thus the left side is at least $(\gamma/2)n\PP(|Y_0-Y'_0|>4w)$. Independence and $\PP(|Y'_0|\le4w)\to1$ prove (E). To see the direction of conditioning in this last argument, put $C_i=\{|Y_i-Y'_i|>4w\}$. Then
\[
 \PP\Big(\bigcup_{i=1}^n C_i\Big)
 =\sum_{i=1}^n \PP\Big(C_i\cap\bigcap_{j=i+1}^{n} C_j^c\Big)
 \ge \sum_i \PP(C_i)\Big(\gamma-\PP\Big(\bigcup_{j=1}^n C_j\Big)\Big).
\]
The first estimate on the maximum makes the subtracted term small. We never condition the past on a future exceedance.

\lead{Collect the contributions} Let $J=\fl{\log_2 N}$. If any $U_j>1/32$ between a large fixed $j_0$ and $J$, start at the last such $j$ and use (D) to obtain $U_J\ge1/64$. Otherwise (D) and (E) give
\[
 U_J\ge c'\sum_{j=j_0}^{J-1} w_j^2\PP(|Y_0|>8w_j)-\sum_{j\ge j_0}\epsilon_j .
\]
The ratios $w_{j+1}/w_j$ are bounded above by two. On $8w_j<|Y_0|\le8w_{j+1}$ the corresponding summand before expectation is at least $Y_0^2/256$. Those intervals cover $(8w_{j_0},8w_J]$, which contains asymptotically all the second moment by (A). Choose $j_0$ with total error smaller than both $1/64$ and $c'/1024$. Thus $U_J$ is bounded away from zero. Since $U_J\le \E Z_{2^J}^2/2^J$, the same fixed-gap variance comparison as in the positive rate proof gives (B).
\end{proof}

\subsection{Truncating just once}

Put $F(x)=\E\min(X_0^2,x^2)$. Slow variation implies
\[
 x^2\PP(|X_0|>x)=o(H(x)),\qquad
 x\E[|X_0|\1_{\{|X_0|>x\}}]=o(H(x)).
\]
Indeed, on the shell $2^j x<|X_0|\le2^{j+1}x$ either left side contributes at most $2^{-j}(H(2^{j+1}x)-H(2^jx))$. After division by $H(x)$ each term tends to zero and is bounded by $2^{-j}2^{(j+1)/2}$ eventually, by iterating $H(2u)/H(u)\le\sqrt2$. Hence $F\sim H$. Choose $a_N\to\infty$ solving $N F(a_N)=a_N^2$, using continuity of $F(x)/x^2$ and its decrease to zero.

Center $X_i\1_{\{|X_i|\le a_N\}}$ and divide by its standard deviation $s_N\sim\sqrt{H(a_N)}$ to get $Y_i$. For fixed $L$, $H(2Ls_N)=o(H(a_N))$ since $H(u)=O(u^{1/2})$ for large $u$ by the same iteration. This gives the first part of (A). The second follows from $s_N\sqrt N\sim a_N$ and slow variation at each fixed fraction of $a_N$. Centering costs $o(1)$ in the original units, and coordinatewise transformations preserve the mixing bounds.

Write $D_N=s_N\|\sum_{i=1}^N Y_i\|_2$. By (B), $D_N\ge c a_N$. The linear lower bound proof for the Brownian limit applies to these rows. For precision, the squared normalized maximum of the individual terms is uniformly integrable by (A), so the same two stopping inequalities give uniform integrability for the squared normalized maximum of partial sums. For a fixed grid of $m$ intervals, delete $r_N\to\infty$, $r_N=o(\sqrt N)$ terms per interval. The unscaled row cost is $o(\sqrt N)$ in $L^2$. The prefix variance comparison bounds the retained block norms by $O(D_N/s_N)$, so summing variances and using mixing gives variance ratio $1/m$ for each interval. Here and below a rounding term has negligible norm.

One uniformity detail is worth spelling out. Write $l=\lceil N/m\rceil$ and normalize the first $l$ terms of the row by their own sum standard deviation $d_l$, so $d_l^2\ge c' l$ eventually for each fixed $m$, with $c'$ independent of $m$. For each $x>0$ the squared normalized maximum of the individual terms has tail expectation tending to zero by (A), for each fixed $m$. In the notation of the two stopping inequalities, with $l$ replacing $n$, the first inequality gives $\limsup_N p_l(x)=O(x^{-2})$ for large $x$, with the constant independent of $m$ because the prefix norm ratio is at most two eventually. Thus one $x_0$ works for every $m$, once $N$ is sufficiently large depending on $m$. The second inequality gives
\[
 F_l(4x)\le16G_l(x)+\tfrac12F_l(x)\qquad(x\ge x_0),
 \quad \limsup_N G_l(x)=0 .
\]
Starting at $x_0$, absorption and iteration now yield
\[
 \sup_m\limsup_N F_l(x_0)<\infty,\qquad
 \lim_{x\to\infty}\sup_m\limsup_N F_l(x)=0 .
\] This is the uniform integrability needed for the Taylor expansion and the union bound over the grid, with $N$ tending to infinity before $m$. The resulting path limit is standard Brownian motion.

Returning to $X$, the expected maximum discrepancy from centered truncation is at most $2N\E[|X_0|\1_{\{|X_0|>a_N\}}]=o(a_N)$. Thus the original paths divided by $D_N$ have the same limit by Markov's inequality, since $D_N\ge c a_N$, and $b_N/D_N\to\sqrt{2/\pi}$ by convergence of first absolute moments. This proves the positive assertion. \hfill\(\square\)
\section{The converse by successive Gaussian corrections}
\label{converse}

Within a group of windows we leave the old signal fixed and add one fresh Gaussian noise sequence. This lets us compare future laws by revealing the entire sequence of updates in order. No inversion of a long filter is necessary.

We will alternate two types of marks whose sums have incompatible limits. Before introducing a new mark we reduce the long-run variance of all older contributions. Each reduction must cost little in uniform mixing, including on histories on which an earlier mark was unusually large.

\subsection{An operation that halves the fluctuations}

A signal has memory $m$ here if each value is a fixed function of i.i.d. site variables on the current and preceding $m$ sites. Write $A_n(x)=\sum_{l=1}^n x_l$ for centered $x$ and
\[
 v(x)^2=\lim_n n^{-1}\E A_n(x)^2=\sum_{|j|\le m}\Cov(x_0,x_j).
\]

Expansion proves the identity. In particular $v$ obeys the triangle inequality on jointly constructed signals, and $v(x)\le\sqrt{2m+1}\|x_0\|_2$. Replacing a signal by any fixed finite average of translates changes its sums by endpoint terms bounded in $L^2$, hence the difference has $v=0$.

Maintain a positive number $t$ and an integer $m\ge1$ bounding memory, with
\[
 v(x)\le t,\qquad \|A_m(x)\|_4\le D t\sqrt m,\qquad D=10^5.      \tag{F}
\]

There is an absolute integer $R$ such that at every multiple $N\ge Rm$ of $m$,
\[
 \|A_N(x)\|_4\le 2t\sqrt N. \tag{F1}
\]
Indeed the $b=N/m$ successive sums on blocks of length $m$ are 1-dependent. Their total variance is $Nv(x)^2+O(D^2t^2m)$ by counting adjacent pairs. In the fourth moment minus three times the squared variance, a sorted quadruple cancels whenever a gap exceeds one, by independence. There are at most $24\cdot 2^3 b$ ordered quadruples left, each contributing at most $4D^4 t^4 m^2$ by Hölder. This proves (F1) on taking $R$ large.

Use any finite list of increasing windows $N_i=16^i$ with $m$ itself a power of 16 and $N_{\min}\ge Rm$. Give the windows nonnegative weights $a_i$ summing to one. With $C=128$, $0<q\le1/64$ and $g$ a fresh sequence of i.i.d. standard Gaussians, set
\[
 U_{i,l}=N_i^{-1}\sum_{r=1}^{N_i}x_{l-r},\qquad
 V_{i,l}=[U_{i,l}]_{Ct/\sqrt{N_i}},\qquad
 y_l=x_l+qtg_l-\sum_i a_i(V_{i,l}-\E V_{i,l}).
 \tag{F2}
\]
Here $[z]_b=\max(-b,\min(z,b))$. Each update is centered with its own fixed constants. We claim (F) holds for $y$ at $t/2$ and $m'=16N_{\max}$.

Indeed $\|U_i-V_i\|_2\le4t/(C\sqrt{N_i})$ at one site by (F1). This signal has memory at most $2N_i$. Its centered version has $v\le 4\sqrt5\,t/C$. Without clipping the weighted average cancels $x$ in $v$, so $v(y)\le(q+4\sqrt5/C)t<t/2$. For the fourth norm split the $m'$ terms of a centered $V_i$ into residue classes modulo $2N_i+1$. A sum of $a$ independent centered variables bounded by $b$ has fourth norm at most $2b\sqrt a$ by expansion. Summing over classes by Cauchy--Schwarz gives at most $4\sqrt3\,Ct\sqrt{m'}$. Add (F1) for $x$ and the Gaussian contribution to obtain the claimed bound. Thus the next window only needs to be a fixed multiple of the preceding memory bound.

\subsection{The cost of a group of windows}

Between operations one may add fresh i.i.d. marks and increase the memory bound. For any finite number of operations starting at i.i.d. standard Gaussians, the resulting signal satisfies, with $q_i$ denoting the value of $q$ in the group of $i$,
\[
 \boxed{\quad\phi(k)^2\le C_0\sum_{i:\,2N_i\ge k} (a_i/q_i)^2 .\quad} \tag{I}
\]
All indices are distinct and increasing across the entire construction.

Fix two arbitrary histories of all the site variables through time zero. Use identical innovations in the gap $1,\ldots,k-1$. This coupling is available because the histories refer to the underlying independent variables. Causality makes every output past event measurable in these histories. All values in the gap at every stage are fixed once its innovations and a history are given. On a future interval $[k,L]$ expose both experiments in order of operations. Expose the original i.i.d. noise and any new marks as separate coordinates. Their conditional laws coincide. For each operation reveal the new \emph{outputs} on $[k,L]$, keeping its fresh Gaussian innovations hidden. Use the common noise and mark laws times Lebesgue measure on the refreshed blocks as a dominating measure. At an operation condition on a \emph{common} realization of all earlier future coordinates. Thus the old values $x_l$ agree throughout $[k,L]$. Values in the gap need not agree. They are still the ones computed before the comparison of densities, since no later input can affect them. In particular, a common exposed output is not a common realization of its hidden Gaussian innovation. The new values are independent Gaussians with common standard deviation $qt$. A window $N_i$ can contribute to the standardized mean displacement at $l$ only if $l<k+N_i$ and $N_i+m\ge k$, because older input differences cannot affect $x_s$ for $s>m$. Its contribution is at most
\[
 \frac{2C a_i}{q\sqrt{N_i}}\,\1_{\{k\le l<k+N_i\}}\1_{\{2N_i\ge k\}} .
\]
The inner product of two normalized interval indicators is $4^{-|i-j|}$. By $2ab\le a^2+b^2$, in each group the squared displacement is at most an absolute constant times the corresponding sum in (I).

Gaussian affinity $\int\sqrt{pq}$ at standardized displacement $u$ equals $e^{-\|u\|^2/8}$ by completing the square. Integrate the last group first, then the preceding one, using these bounds uniform in the common history. The costs in the exponent add. Total variation is bounded by $\sqrt{1-(\int\sqrt{pq})^2}$ by Cauchy--Schwarz. This proves (I) with $C_0=(5/3)C^2$ by the geometric row sum, after projection to the final output and averaging over the common gap. Conditioning on an output past event merely changes the mixture of histories. Cylinder approximation extends the result to the full future.

\subsection{Spending a prescribed bound}

Let $\mathcal I(h)=\infty$. Put $K_l=16^{2^{l+1}}$, $H_l=h(K_l)$ for $l\ge1$. Set $d_1=0$. For $2^{l-1}<i\le2^l$ allow a budget
\[
 d_i=\eta\,2^{-l/2}\sqrt{H_l^2-H_{l+1}^2},
\]
where $\eta>0$ is a free constant. We also select infinitely many special indices $l$ with $H_l$ dropping by at least a factor two between successive selections. In these selected groups add $\eta\,2^{-l/2}H_l$ to every $d_i$. For all $k$,
\[
 \sum_{2N_i\ge k}d_i^2\le C_1\eta^2 h(k)^2. \tag{B1}
\]
Indeed start at the first eligible group. Then $k\le K_l$, the differences of squares telescope and the extra squares form a geometric sum. Thus imposing $a_i\le q_i d_i$ suffices.

At each selected $L$,
\[
 \sum_{i\le2^L} d_i\ge c_1\eta\sum_{l=1}^L 2^{l/2}H_l
 \ge c_2\eta\, A( K_L)-O_h(\eta).                  \tag{B2}
\]
For the first inequality use $H_l\le H_L+\sum_{r=l}^{L-1}\sqrt{H_r^2-H_{r+1}^2}$, exchange the sums and sum the geometric progression. The term $H_L$ is covered by the extra budget at $L$. The second is dyadic grouping, with an absolute constant for the fixed bases. Here $A(x)=\sum_{1\le j\le\log_2 x}h(2^j)/\sqrt j$. Thus $\sum d_i=\infty$ while $d_i\to0$.

Start from $x=g^{(0)}$, $m=1$, $t=1$. At each operation skip the fixed number of indices needed for $N_{\min}\ge Rm$, then take successive weights $q d_i$ up to total one, reducing the last if necessary. Use $q=1/64$ except as specified below. The discarded budget per operation is bounded by an absolute constant after starting sufficiently late that $d_i\le1$. Consequently an interval of budget $W$ devoted to ordinary operations permits at least $cW-O(1)$ halvings. One incomplete operation can be discarded at an endpoint. The fourth-moment estimate permits, for instance, $R=10^4D^4$ by the count in (F1).

\subsection{Inserting rare marks}

Use $L_s$ for the successive special indices. They can be chosen from any prescribed infinite set, as sparsely as needed. At stage $s$ use indices up to $2^{L_s}$, and put $n_s=16^{2^{L_s}+b}$ with $b$ a fixed integer large enough that $n_s\ge Rm$ whatever the final window. Discard between stages all indices up to $\log_{16}n_s$. After mark $s$, in the first $s$ operations of the next stage, take $q=1/(64s^2)$. This costs only a finite amount of budget depending on $s$.

Write $A_s=A(K_{L_s})$. In each stage the amount already spent or skipped in earlier stages is fixed before selecting $L_s$. The budget without the extra terms has divergent sum, since $H_l\le\sum_{r\ge l}\sqrt{H_r^2-H_{r+1}^2}$ and one may sum with weights $2^{l/2}$. Thus the finitely many special operations can be finished before reaching the new selected group. By (B2) and the ordinary halving count we can ensure that the final parameter is at most $e^{-2c\eta A_s}$ for some absolute $c>0$, by taking $L_s$ sufficiently large. Set
\[
 e_s=e^{-c\eta A_s}\quad\text{for finite variance},\qquad
 e_s=1\quad\text{for infinite variance}.
\]
In the finite case require $e_{s+1}\le2^{-s}e_s$. In both cases $e_s\sqrt{n_s}\to\infty$, since $A(x)=O_h(\sqrt{\log x})$. Take $n_{s+1}\ge n_s^4$.

Add the centered version of a fresh i.i.d. sequence $J_s$ with
\[
 J_{s,l}=e_s\sqrt{n_s}\,V_{s,l}\,\1_{\{U_{s,l}\le1/n_s\}} .
\]
All innovations are independent. The $U$ are uniform on $[0,1]$. Use $V=H_*/\sqrt{4/3}$ where $\PP(H_*>u)=u^{-8}$ for $u\ge1$ at odd stages, and multiply by a fair independent sign at even stages. Then $\E V^2=1$ and the sixth moment is finite. Reset $t=2e_s$, $m=n_s$. This preserves (F). The new i.i.d. part has $v\le e_s$ and its sum over $n_s$ sites has fourth norm at most $10e_s\sqrt{n_s}$ by expansion. For the old signal use (F1) and the bound on its final parameter.

\lead{Why the marks survive} At $n_s$ the normalized old sum, in units $\sqrt{n_s}$, has norm $o(e_s)$ by (F1). The next stage starts at $t=2e_s$ and successively halves it. Its total Gaussian standard deviations sum to $O(e_s(s^{-2}+2^{-s}))$, since only after $s$ operations is the usual noise restored. Later stages obey the same estimates starting at their own parameters. Thus all subsequent noises cost $o(e_s)$ in these units by the triangle inequality in both cases.

Each later clipped term costs at most $2Ca_i t\sqrt{n_s/N_i}$ in these units by its pointwise range. Here $t\le2e_s$ and $N_i>n_s$, so their sum is $o(e_s)$ by the geometric lengths and $\sup_{i>\log_{16} n_s}d_i\to0$. Subsequent centered marks cost at most $\sum_{r>s}e_r=o(e_s)$ in $L^2$ in the finite case. In the infinite case their $L^1$ cost is at most $2\sum_{r>s}\sqrt{n_s/n_r}=o(1)$.

The infinite output $X$ exists in $L^1$ at every site, and in $L^2$ in the finite case, by the same summable bounds. It is stationary. The bounds (I) and (B1) pass to finite blocks by testing the event inequality first on continuous functions in $[0,1]$ and approximating indicators by regularity, then to all events by cylinder approximation. Thus $\phi(k)\le C_2\eta h(k)$. For fixed $\eta$ we can also make $\phi(1)<1/4$ by starting far enough along the summable series of squares.

We proved, with $p=2$ or $1$ respectively,
\[
 \frac{\|S_{n_s}-A_{n_s}(J_s-\E J_s)\|_p}{e_s\sqrt{n_s}}\to0 .
\]
The binomial count with parameters $n_s,1/n_s$ tends to Poisson of mean one. Given this count, the marks are independent with their original law. Thus $S_{n_s}/(e_s\sqrt{n_s})$ has two centered compound Poisson limits. Their absolute first moments are the corresponding limits of normalized first moments by the bounded second moments of the mark sums. In the finite case $\sigma_{n_s}/(e_s\sqrt{n_s})\to1$ by the same comparison.

One limit is bounded below, the other is unbounded on both sides. No nonconstant affine images can coincide. Indeed on either subsequence tightness after affine rescaling bounds the multipliers by considering two separated intervals of positive limiting mass. Then the translations are bounded. Extract convergent parameters. A nondegenerate limit requires a nonzero slope. This excludes every nondegenerate full affine limit.

Write $b_n=\E|S_n|$. The selected $b_{n_s}$ diverge. For $n>m$, put $U=S_{n-m}$ and $V=S_n-U$. Testing with the sign of $V$ and conditioning on the past gives
\[
 b_n\ge b_m-2\phi(1)\E|U|\ge b_m-2\phi(1)(b_n+b_m).
\]
Thus $b_n\to\infty$, and $\sigma_n\to\infty$ in the finite case.

\subsection{Two types of marginal tails}

Let $F(x)=\sum_s\PP(|J_{s,0}|>x)$. For $a\ge1$ we have $F(ax)\ge a^{-8}F(x)$, and $F(x)$ is bounded below by a positive multiple of $x^{-8}$ eventually. The tail of $|\sum_s J_{s,0}|$ is comparable to $F$. For the lower bound keep exactly one active mark, using $\prod_s(1-1/n_s)>0$. For the upper bound, at least one active mark must exceed $x$ divided by the number of active marks in magnitude. For mark $s$ this number on activation is $1+K_{-s}$, where $K_{-s}$ counts other active marks independently. Its eighth moment is uniformly bounded since the count has uniformly bounded exponential moments by the product formula. Sum the resulting bounds $\E(1+K_{-s})^8\PP(|J_{s,0}|>x)$. The rest of $X_0$ is a Gaussian plus a bounded variable, so comparison at $x/2$ and $2x$ preserves the two-sided bounds. In particular the tail has dominated variation. This control at a doubling is weaker than a comparison uniform over dilation factors. For example, put $r_s=e_s\sqrt{n_s}$. At $x=a r_s$ with fixed $a\ge1$ the $s$th term of $F(x)$ is a fixed positive multiple of $a^{-8}/n_s$. The other terms together are $o(1/n_s)$. Indeed later activations have this bound, and earlier terms cost at most $C\sum_{j<s}n_j^3/r_s^8=o(1/n_s)$ since $r_s=n_s^{1/2-o(1)}$ and $n_s\ge n_{s-1}^4$. Thus for $D(x)=x^2\PP(|X_0|>x)$,
\[
 \limsup_s D(a r_s)/D(r_s)\le C a^{-6}
\]
with $C$ independent of $a$. This excludes the positive lower bound uniform in $a$ discussed in \cite[pp.~6--7]{gr20}. Independence between the bounded corrections and the marks is unnecessary here. If $J=\sum_s J_{s,0}$ and $R=X_0-J$, the two comparisons are
\[
 \PP(|J|>2x)-\PP(|R|>x)\le\PP(|X_0|>x)
 \le\PP(|J|>x/2)+\PP(|R|>x/2).
\]
The correction bounds in (F2) are summable over the distinct geometric lengths, and the Gaussian standard deviations are summable over stages. The centering constants of the marks are summable as well. Hence the error tails are $o(x^{-8})$.

If $e_s=1$, the marginal has infinite second moment, since the integral of the tail comparison counts $\sum_s\E J_{s,0}^2$. Also $x^2 F(x)=O(1)$ by splitting at $n_s=x^2$, using the fourth moment below that split and the hit probabilities above. Geometric growth gives bounded total in both ranges after multiplication by $x^2$. Hence $H(ax)-H(x)=O_a(1)$ for each $a>1$, proving slow variation.

This proves the two converse assertions of Theorem~\ref{main}. In particular a slowly varying truncated second moment does not by itself make Peligrad's normalization effective.

\subsection{A consequence for interlaced mixing}
Bradley \cite[p.~114, Question~2]{br} asks whether $\phi$-mixing implies $\rho^*$-mixing. Here $\rho^*(k)$ permits two sets of indices at distance at least $k$, in any order. Bradley already pointed out that a positive answer would imply the conjectured CLT. In fact the finite-variance examples have $\rho^*(k)=1$ for every $k$.

To see the exact obstruction, suppose $r=\rho^*(k)<1$ at a single lag, and put $D=(1+r)/(1-r)$. For sums on mutually $k$-separated blocks, changing signs changes the squared norm by a factor at most $D$. Indeed if $U,V$ are the two group totals, $2|\E UV|\le r(\E U^2+\E V^2)$. Averaging over all signs therefore compares the variance to the sum of the individual variances within a factor $D$. Alternate blocks of a fixed length $l\ge k$ and gaps of length $k$. With $m=\lfloor n/(l+k)\rfloor$ the triangle inequality gives
\[
 \sigma_n\ge\sqrt m\,(D^{-1/2}\sigma_l-D^{1/2}\sigma_k)-(l+k)\|X_0\|_2 .
\]
Choose $l$ large enough to make the bracket positive. The linear lower bound now gives the Brownian limit, a contradiction. This argument also shows why a positive implication for Markov chains would be consistent with the examples.

\end{document}